\documentclass[12pt,a4paper]{amsart}

\usepackage[margin=1in]{geometry}
\usepackage{lmodern,microtype}
\usepackage{graphicx,tikz,enumerate}
\usepackage[colorlinks=true,linkcolor=blue]{hyperref}

\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}

\definecolor{teal}{HTML}{096B66}
\definecolor{plum}{HTML}{743D66}
\definecolor{ink}{HTML}{273F50}
\newcommand{\yes}{\textup{\mdseries\scshape yes}}
\newcommand{\no}{\textup{\mdseries\scshape no}}

\begin{document}

\title{A countable graph with no unfriendly $2$-coloring}
\author{Jun Le Goh}
\date{\today}
\maketitle

A $2$-coloring $c$ of a graph $G$ is \emph{unfriendly} if for every vertex $v$ in $G$, we have
\[ |\{w \in N(v): c(w) \neq c(v)\}| \geq |\{w \in N(v): c(w) = c(v)\}|. \]
Here $N(v)$ is the set of vertices which are adjacent to $v$ in $G$.

In particular, if $v$ has infinite degree, then it must have infinitely many neighbors of opposite color.

\begin{theorem} \label{thm}
There is a countable graph $G$ with no unfriendly $2$-coloring.
\end{theorem}

We summarize the history of this problem as follows. In the 1980s, Cowen and Emerson (\cite{CE}, see \cite{Cowen2021})
conjectured that every graph admits an unfriendly $2$-coloring. Aharoni, Milner and
Prikry \cite{AMP} affirmed this for graphs with only finitely many
vertices of infinite degree.
Shelah and Milner \cite{SM} then refuted the conjecture by constructing an uncountable counterexample (of size larger than the continuum). The central question became whether every \emph{countable} graph has an unfriendly $2$-coloring. This form of the conjecture was popularized by Diestel in his textbook \cite{Diestel2005}. Over the next two decades several partial (positive) results were established:
\begin{itemize}
  \item rayless graphs (Bruhn, Diestel, Georgakopoulos, Spr{\"u}ssel~\cite{BDGS})
  \item graphs containing no subdivision of the countably infinite complete graph (Berger~\cite{Berger})
  \item graphs with no alternating ray (Aurichi, Real~\cite{AR})
  \item line graphs (Kalinowski, Pil{\'s}niak, Stawiski~\cite{KPS}).
\end{itemize}

Theorem \ref{thm} refutes the conjecture. This note is organized as follows. In pgs.\ 2 and 3, we describe basic features of the construction and conduct a basic analysis. The formal construction of $G$ is on pg.\ 4. Finally, we verify that the construction has the desired properties.

In our graph $G$, the set of vertices of infinite degree in $G$ forms an infinite independent set, so this gives a negative answer to a question of Oger \cite[pg.\ 6]{Oger}.

\vfill

\paragraph{\textbf{Acknowledgements.}} We acknowledge the independent simultaneous work of:
\begin{itemize}
  \item Louis DeBiasio, who found a counterexample of size $\aleph_1$ (personal communication);
  \item Jan Ouborny \cite{Ouborny2026}, who found a countable counterexample with the property that deleting all infinite-degree vertices leaves a forest of finite trees.
\end{itemize}
We used OpenAI Codex to find a countable counterexample, formalize it in Lean and prepare a Palomar submission \cite{Goh2026}. The construction below is a simplification, also found by OpenAI Codex. Our knowledge of unfriendly partitions resulted from ongoing joint work with David Belanger, Vittorio Cipriani, Linus Richter, Frank Stephan, and Haoyun Tang. We thank them for helpful discussions.

This note was drafted by hand; editing, error-checking, figures, and references were done by OpenAI Codex.

\newpage

\section{Construction} \label{sec:cons}

We arrange the graph $G$ in rows and columns numbered $0,1,2,\ldots$. In any hypothetical unfriendly coloring of $G$, we will associate a \yes/\no\ bit to each column by comparing the colors of two fixed vertices in the column. The graph is designed so that
\begin{equation*}
\text{column }k\text{ says \yes\ if and only if every column }\ell > k\text{ says \no.}
\end{equation*}
This is impossible. If column $k$ says \yes, then every later column says \no, including column $k+1$. But every column after $k+1$ says \no, so column $k+1$ must also say \yes. If all columns say \no, then column $0$ must say \yes.

Think of information as flowing leftwards along rows and upwards along columns. To \emph{connect} two disjoint sets of vertices is to add all edges between them into $G$.

Row $k$ begins in column $k$ with an anticlique $T_k$ of \emph{terminals}. These are the only vertices of infinite degree. The row continues as in Figure~\ref{fig:row}; we suppress the subscript $k$ for readability. The size parameter $m$ will be defined later.

\begin{figure}[h!]
\centering
\resizebox{\linewidth}{!}{%
\begin{tikzpicture}[font=\small, g/.style={circle,draw=ink,thick,minimum size=12mm,inner sep=1pt},
  e/.style={draw=ink,thick}]
\foreach \n/\x/\y/\l/\countval in {t/0/0/T/8m,d/2.8/0/D/4m,s/5.6/0/S/4m,x/8.4/0/X/8m,p/11.2/0/P/{4m+1},dp/2.8/-1.77/D'/3m,sp/5.6/-1.77/S'/3m}{
\node[g] (\n) at (\x,\y) {\shortstack{\(\l\)\\[-1pt]\(\countval\)}};
}
\draw[e] (t)--(d)--(s)--(x)--(p) (d)--(dp) (s)--(sp);
\node[g,minimum size=17mm] (r) at (14.1,0) {\shortstack{\(R\)\\[-1pt]\scriptsize \((4m+1)\)\\[-2pt]\scriptsize \(\times(8m+1)\)}};
\draw[e,dashed] (p)--(r);
\draw[e,densely dotted,rounded corners=3pt] (10.17,-1.51) rectangle (15.23,1.42);
\node at (12.7,-1.17) {\(8m+1\) readers per output};
\node at (12.7,-1.87) {cell \(C_{k,k+1}\)};
\draw[e,rounded corners=3pt] (t.north)--(0,1.81)--(12.62,1.81)--(12.62,.65)--(r.135);
\foreach \n/\l in {d/test,s/reference,x/inversion,p/outputs}
 \node[above=2pt] at (\n.north) {\l};
\node[below=2pt] at (t.south) {terminals};
\node at (14.1,1.14) {readers};
\node[draw=teal,rounded corners=2pt,text=teal,inner sep=3pt] (uu) at (4.2,-.68) {all \(U\)};
\node[draw=plum,rounded corners=2pt,text=plum,inner sep=3pt] (vv) at (4.2,-1.77) {all \(U'\)};
\draw[teal,thick] (d.south east)--(uu.west) (s.south west)--(uu.east);
\draw[plum,thick] (dp.east)--(vv.west) (sp.west)--(vv.east);
\node[align=center] at (8.4,-1.77) {\(D,S\) meet all \(U\)\\\(D',S'\) meet all \(U'\)};
\end{tikzpicture}%
}
\caption{The beginning of row $k$. Each circle shows an anticlique and its size. Solid lines between circles indicate that the corresponding anticliques are connected. The dashed line between $P$ and $R$ indicates a different type of connection, to be specified. $U$ and $U'$ will be explained later.}\label{fig:row}
\end{figure}

Connect $T$ to $D$, $D$ to $D'$ and $S$, and $S$ to $S'$. Both $D$ and $S$ are connected to $U_{j,k}$ for every $j<k$. Similarly, both $D'$ and $S'$ are connected to $U'_{j,k}$ for every $j<k$. ($U_{j,k}$ and $U'_{j,k}$ belong to row $j$.) Continue to the right by connecting $S$ to $X$ and $X$ to $P=P_{k,k+1}$. 

\begin{definition}
Given a $2$-coloring of $G$, column $k$ says \yes\ if $D_k \cup S_k$ is monochromatic. Otherwise it says \no.
\end{definition}

Observe that all vertices of $X$ have the same $8m+1$ neighbors, so $X$ is monochromatic. If $P$ happens to be monochromatic, its $4m+1$ vertices outnumber the $4m$ vertices of $S$, forcing $X$ to take the opposite color to $P$. We will arrange that the groups $U_{j,k}$ together have fewer than $m$ vertices, so $X$ in turn outnumbers all other neighbors of each vertex of $S$. Thus $S$ copies $P$ whenever $P$ is monochromatic.

The \emph{outputs} $P$ and \emph{readers} $R=R_{k,k+1}$ form the \emph{cell} $C_{k,k+1}$ in column $k+1$. The dashed line means that each output is adjacent to its own set of $8m+1$ readers, and each reader is adjacent to exactly one output. Connect $T$ to $R$ and to all readers in every later cell of row $k$.

The remaining two groups in row $k$, column $k+1$ are $U_{k,k+1}$ and $U'_{k,k+1}$. Connect each to the whole cell $P\cup R$ and to the next outputs $P_{k,k+2}$. The figure below shows their connections to the diagonal for $k=0$.

\begin{center}
\resizebox{\linewidth}{!}{%
\begin{tikzpicture}[font=\small,
 g/.style={circle,draw=ink,thick,inner sep=1pt,minimum size=13mm,fill=white,align=center},
 e/.style={draw=ink,thick},box/.style={draw=ink,densely dotted,thick,rounded corners=3pt},
 wire/.style={line width=1.1pt,rounded corners=3pt,preaction={draw=white,line width=4pt}},
 u/.style={wire,draw=teal},v/.style={wire,draw=plum}]
\fill[ink!4,rounded corners=5pt] (1.55,2.85) rectangle (11.45,-8.05);
\foreach \xx/\txt in {0/0,6.5/1,14/2}
 \node[font=\bfseries] at (\xx,3.23) {Column \txt};
\node[font=\bfseries] at (0,2.38) {Row 0};
\node[font=\bfseries] at (0,-4.7) {Row 1};
\foreach \id/\xx/\yy/\lbl/\cnt in {
 t0/0/1.45/T_0/8,x0/0/0/X_0/8,p/2.95/0/P_{01}/5,r/5.15/0/R_{01}/45,
 p2/12.9/0/P_{02}/205,r2/15.1/0/R_{02}/{83\,845},
 x/10.45/-4.7/X_1/408,p3/12.9/-4.7/P_{12}/205,r3/15.1/-4.7/R_{12}/{83\,845}}{
 \node[g] (\id) at (\xx,\yy) {\(\lbl\)\\[-1pt]\(\cnt\)};
}
\foreach \id/\xx/\yy/\lbl/\cnt/\col in {
 a/8.25/1.12/U_{01}/50/teal,b/8.25/-1.12/U'_{01}/50/plum,
 t/2.95/-4.7/T_1/408/brown,d/5.15/-4.7/D_1/204/teal,s/7.55/-4.7/S_1/204/teal,
 dp/5.15/-6.82/D'_1/153/plum,sp/7.55/-6.82/S'_1/153/plum}{
 \node[g,draw=\col,very thick] (\id) at (\xx,\yy) {\(\lbl\)\\[-1pt]\(\cnt\)};
}
\foreach \xx/\yy/\lbl/\nn in {4.05/0/01/9,14/0/02/409,14/-4.7/12/409}{
 \draw[box] (\xx-2.02,\yy+.88) rectangle (\xx+2.02,\yy-1.37);
 \node[font=\footnotesize] at (\xx,\yy-.99) {\nn\ readers per output};
 \node[below=2pt] at (\xx,\yy-1.37) {\(C_{\lbl}\)};
}
\draw[e,dashed] (p)--(r) (p2)--(r2) (p3)--(r3);
\draw[e] (x0)--(p) (6.07,.37)--(a.west) (6.07,-.37)--(b.west)
 (a.east)--(p2.165) (b.east)--(p2.195)
 (t)--(d)--(s)--(x)--(p3) (d)--(dp) (s)--(sp);
\draw[e,rounded corners=3pt] (t0)--(1.1,1.45)--(1.1,2.32)--(16.25,2.32)
 (r.north)--(5.15,2.32) (r2.north)--(15.1,2.32)
 (t.north)--(2.95,-3.24)--(16.25,-3.24) (r3.north)--(15.1,-3.24);
\foreach \yy in {2.32,-3.24} \node[right] at (16.25,\yy) {\(\cdots\)};
\draw[u] (a.220)--(6.65,.34)--(6.65,-2.5)--(5.15,-2.5)--(d.north);
\draw[u] (a.245)--(7.15,.22)--(7.15,-2.5)--(7.55,-2.5)--(s.north);
\draw[v] (b.300)--(8.87,-2.12)--(8.87,-6.82)--(sp.east);
\draw[v] (b.325)--(9.48,-2.12)--(9.48,-7.77)--(5.15,-7.77)--(dp.south);
\end{tikzpicture}}
\end{center}

The lines ending on the dotted frame mean that every vertex in $U_{01}$ or $U'_{01}$ meets all $50$ vertices of $C_{01}$. Each also meets all $205$ outputs in $P_{02}$. 

Before formally specifying the graph $G$, we shall prepare for the verification by studying the situation in the figure above. Consider cases depending on whether column $1$ says \yes\ or \no.

\begin{itemize}
  \item[\no\ case] We will show that $D_1$ and $S_1$ have opposite colors, as do $D'_1$ and $S'_1$. The two groups of $204$ cancel at $U_{01}$, and the two groups of $153$ cancel at $U'_{01}$. All vertices in $U_{01}\cup U'_{01}$ now see the same $255$ remaining neighbors, so they agree even if $P_{02}$ is mixed.

  If $P_{02}$ is red, its $205$ vertices outnumber the $50$ in $C_{01}$, so $U_{01}$ and $U'_{01}$ are blue. Together they give each vertex of $C_{01}$ $100$ blue neighbors. An output has only $17$ other neighbors (its $9$ readers and the $8$ vertices of $X_0$), and a reader has only $9$ (its output and the $8$ terminals). Thus the whole cell $C_{01}$ copies $P_{02}$ whenever $P_{02}$ is monochromatic.

  \item[\yes\ case] Suppose $D_1\cup S_1$ is red. At each vertex of $D'_1$, the $204$ red neighbors in $D_1$ outnumber the $50$ neighbors in $U'_{01}$. The same holds for $S'_1$ with $S_1$ in place of $D_1$, so $D'_1\cup S'_1$ is blue. At $U_{01}$ the $408$ red vertices outnumber the $255$ remaining neighbors. At $U'_{01}$ the $306$ blue vertices do the same. Thus $U_{01}$ is blue and $U'_{01}$ is red, regardless of the colors in $P_{02}$.

  The two groups of $50$ cancel at every vertex of $C_{01}$. Each reader now sees the eight terminals in $T_0$ and its own output. If at least five terminals are red, every reader is blue. Each output then has $9$ blue readers and only $8$ other remaining neighbors in $X_0$, so $P_{01}$ is red. If the terminals split evenly, each reader takes the opposite color to its own output.
\end{itemize}

\newpage

We now specify $G$ formally. Put $b_0=0$ and $m_0=1$. Recursively define
\[
 b_{k+1}=2(4m_k+1)^2,\qquad m_{k+1}=1+(k+1)b_{k+1}.
\]
Thus $b_k$ is even and $b_k\leq kb_k=m_k-1$ for every $k$. Also $m_{k+1}>b_{k+1}>m_k$.
For $j<k$ write
$C_{j,k}=P_{j,k}\cup R_{j,k}$. Each such cell has size $b_k$, since
$(4m_{k-1}+1)(8m_{k-1}+2)=b_k$.

For each $k$, $G$ contains exactly the following finite anticliques and edges:
\begin{itemize}
  \item $T_k$ of size $8m_k$, connected to $D_k$ and $R_{k,\ell}$ for $\ell>k$
  \item $D_k$ of size $4m_k$, connected to $T_k$, $D'_k$, $S_k$ and $U_{j,k}$ for $j<k$
  \item $S_k$ of size $4m_k$, connected to $D_k$, $S'_k$, $X_k$ and $U_{j,k}$ for $j<k$
  \item $D'_k$ of size $3m_k$, connected to $D_k$ and $U'_{j,k}$ for $j<k$
  \item $S'_k$ of size $3m_k$, connected to $S_k$ and $U'_{j,k}$ for $j<k$
  \item $X_k$ of size $8m_k$, connected to $S_k$ and $P_{k,k+1}$
  \item $P_{k,k+1}$ of size $4m_k+1$, connected to $X_k$, $U_{k,k+1}$ and $U'_{k,k+1}$
  \item for each $j<k$, $P_{j,k+1}$ of size $4m_k+1$, connected to $U_{j,k}$, $U'_{j,k}$, $U_{j,k+1}$ and $U'_{j,k+1}$
  \item for each $j\leq k$, $R_{j,k+1}$ of size $(4m_k+1)(8m_k+1)$, connected to $T_j$, $U_{j,k+1}$ and $U'_{j,k+1}$. Partition $R_{j,k+1}$ into sets of $8m_k+1$ readers, one set per output in $P_{j,k+1}$. Join each reader to its own output.
  \item for each $j<k$, $U_{j,k}$ of size $b_k$, connected to $D_k$, $S_k$, $C_{j,k}$ and $P_{j,k+1}$
  \item for each $j<k$, $U'_{j,k}$ of size $b_k$, connected to $D'_k$, $S'_k$, $C_{j,k}$ and $P_{j,k+1}$.
\end{itemize}

The figure below shows columns $0$--$2$ and the outputs in column $3$.

\begin{center}
\resizebox{\linewidth}{!}{%
\begin{tikzpicture}[
  xscale=1.12,font=\small, every node/.style={inner sep=1pt},
  bank/.style={circle,draw=ink,thick,fill=white,minimum size=9.7mm,
               inner sep=.45pt,align=center},
  upedge/.style={draw=ink,semithick}, rail/.style={upedge,rounded corners=2pt},
  cell/.style={upedge,densely dotted,thick,rounded corners=2pt},
  wire/.style={line width=.95pt,rounded corners=2pt,
               preaction={draw=white,line width=3.4pt}},
  uwire/.style={wire,draw=teal}, vwire/.style={wire,draw=plum},
  smalltext/.style={font=\footnotesize,text=ink}]
\newcommand{\upbank}[2]{\(#1\)\\[-2pt]{\scriptsize \(#2\)}}
\newcommand{\upwide}[1]{\resizebox{23pt}{6.4pt}{\(#1\)}}
\fill[ink!5,rounded corners=4pt] (4.79,2.81) rectangle (9.70,-6.35);
\foreach \k/\xx/\val in {0/2.30/1,1/7.24/51,2/12.14/{168\,101}}{
  \node[font=\bfseries,text=ink] at (\xx,2.49) {Column \k};
  \node[smalltext] at (\xx,2.03) {\(m_{\k}=\val\)};
}
\node[smalltext,align=center] at (15.27,2.25) {Next\\outputs};
\foreach \i/\tx/\yy/\sizeT in {
  0/.55/0/8,1/5.45/-4.10/408,2/10.35/-8.20/{\upwide{1\,344\,808}}}{
  \node[bank,draw=brown,very thick] (t\i) at (\tx,\yy) {\upbank{T_{\i}}{\sizeT}};
  \node[bank] (p\i3) at (15.27,\yy) {\upbank{P_{\i3}}{\upwide{672\,405}}};
  \draw[rail] (t\i.north)--(\tx,\yy+1.30)--(15.49,\yy+1.30)
    node[right] {\(\cdots\)};
  \node[font=\footnotesize\bfseries,text=ink,anchor=south west]
    at (\tx-.17,\yy+1.31) {Row \i};
}
\foreach \id/\xx/\yy/\np/\nr/\per/\nv in {
  01/4.90/0/5/45/9/50,
  02/9.80/0/205/{83\,845}/409/{84\,050},
  12/9.80/-4.10/205/{83\,845}/409/{84\,050}}{
  \begin{scope}[shift={(\xx,\yy)}]
    \draw[cell] (.03,-1.05) rectangle (2.82,.66);
    \node[bank] (p\id) at (.70,0) {\upbank{P_{\id}}{\np}};
    \node[bank] (r\id) at (2.14,0) {\upbank{R_{\id}}{\nr}};
    \draw[upedge,dashed] (p\id)--(r\id);
    \draw[upedge] (r\id.north)--(2.14,1.30);
    \node[smalltext] at (1.425,-.78) {\per\ per output};
    \node at (1.425,-1.32) {\(C_{\id}\)};
    \node[bank,draw=teal,very thick] (u\id) at (3.80,.64) {\upbank{U_{\id}}{\nv}};
    \node[bank,draw=plum,very thick] (v\id) at (3.80,-.64) {\upbank{U'_{\id}}{\nv}};
    \draw[upedge] (2.82,.25)--(u\id.west) (2.82,-.25)--(v\id.west);
  \end{scope}
}
\foreach \id/\nextid in {01/02,02/03,12/13}
  \draw[upedge] (u\id.east)--(p\nextid.160) (v\id.east)--(p\nextid.200);
\foreach \k/\nextid/\xx/\yy/\side/\primecount/\largecount in {
  0/01/0/0/4/3/8,1/12/4.90/-4.10/204/153/408,
  2/23/9.80/-8.20/{\upwide{672\,404}}/{\upwide{504\,303}}/{\upwide{1\,344\,808}}}{
  \begin{scope}[shift={(\xx,\yy)}]
    \node[bank,draw=teal] (d\k) at (1.72,0) {\upbank{D_{\k}}{\side}};
    \node[bank,draw=teal] (s\k) at (2.89,0) {\upbank{S_{\k}}{\side}};
    \node[bank] (x\k) at (4.06,0) {\upbank{X_{\k}}{\largecount}};
    \node[bank,draw=plum] (dp\k) at (1.72,-1.28) {\upbank{D'_{\k}}{\primecount}};
    \node[bank,draw=plum] (sp\k) at (2.89,-1.28) {\upbank{S'_{\k}}{\primecount}};
    \draw[upedge] (t\k)--(d\k)--(s\k)--(x\k)--(p\nextid)
                (d\k)--(dp\k) (s\k)--(sp\k);
    \ifnum\k>0
      \draw[uwire] (d\k.north)--(1.72,.83)--(3.05,.83)--(3.05,.92-\yy)--(u0\k.150);
      \draw[vwire] (dp\k.south)--(1.72,-2.07)--(4.72,-2.07)--(4.72,-1.08-\yy)--(v0\k.330);
      \draw[teal,line width=.95pt] (s\k.north)--(2.89,.83);
      \fill[teal] (2.89,.83) circle[radius=1.35pt];
      \fill[plum] (2.89,-2.07) circle[radius=1.35pt];
      \draw[plum,line width=.95pt] (sp\k.south)--(2.89,-2.07);
    \fi
  \end{scope}
}
\draw[teal,line width=.95pt] (12.85,-3.18)--(u12.150);
\fill[teal] (12.85,-3.18) circle[radius=1.45pt];
\draw[plum,line width=.95pt] (14.52,-5.18)--(v12.330);
\fill[plum] (14.52,-5.18) circle[radius=1.45pt];
\begin{scope}[shift={(.20,-7.13)}]
  \node[anchor=west,font=\small\bfseries,text=ink] at (0,.55) {Reading the diagram};
  \draw[upedge] (.03,0)--(.97,0);
  \draw[upedge,dashed] (.03,-.58)--(.97,-.58);
  \draw[cell] (.03,-1.37) rectangle (.62,-.95);
  \draw[upedge] (.62,-1.16)--(.97,-1.16);
  \foreach \yy/\txt in {0/{All edges between two groups},
    -.58/{Each output joined to its own readers},
    -1.16/{A connection to every vertex of the cell},
    -1.74/{A crossing without a connection}}{
    \node[smalltext,anchor=west] at (1.14,\yy) {\txt};
  }
  \draw[upedge] (.03,-1.74)--(.97,-1.74);
  \draw[uwire] (.50,-1.94)--(.50,-1.54);
\end{scope}
\node at (10.35,-10.20) {\(\vdots\)};
\node at (15.27,-10.20) {\(\ddots\)};
\end{tikzpicture}%
}
\end{center}

\newpage

\section{Verification} \label{sec:ver}

Fix a hypothetical unfriendly coloring of $G$. By the color of a monochromatic set we mean the common color of its vertices.

\begin{lemma}\label{lem:diagonal}
For every $k$, the sets $D_k$ and $S_k$ are each monochromatic, and $D'_k$ and $S'_k$ have the opposite colors to $D_k$ and $S_k$, respectively. Thus if column $k$ says \no, then $D_k$ and $S_k$ have opposite colors.
\end{lemma}
\begin{proof}
The $k$ groups $U_{j,k}$ have $kb_k=m_k-1$ vertices altogether, as do the $k$ groups $U'_{j,k}$. The vertices of $D_k$ have a common neighborhood of size
\[
  8m_k+3m_k+4m_k+kb_k=16m_k-1.
\]
This is odd, so all vertices of $D_k$ face the same strict majority and take the same color. The same argument applies to $S_k$, with $X_k$ in place of $T_k$. Thus comparing one fixed vertex of $D_k$ with one of $S_k$ determines the answer in column $k$. At each vertex of $D'_k$, the $4m_k$ vertices of $D_k$ outnumber the $m_k-1$ other neighbors. Thus $D'_k$ has the opposite color to $D_k$, and similarly for $S'_k$ and $S_k$.
\end{proof}

\begin{lemma} \label{lem:test}
For every $k$ the following hold.
\begin{enumerate}
  \item If $P_{k,k+1}$ is monochromatic, it has the same color as $S_k$.
  \item If every terminal in $T_k$ has the opposite color to $S_k$, then column $k$ says \yes.
  \item If column $k$ says \yes, then a strict majority of the terminals in $T_k$ have the opposite color to $S_k$.
\end{enumerate}
\end{lemma}
\begin{proof}
(1) Suppose $P_{k,k+1}$ is monochromatic, say red. At each vertex of $X_k$, the $4m_k+1$ red neighbors in $P_{k,k+1}$ outnumber the $4m_k$ neighbors in $S_k$, so $X_k$ is blue. At every vertex of $S_k$, the vertices of $X_k$ form a strict majority since
\[
  8m_k>3m_k+4m_k+kb_k=8m_k-1.
\]
Hence $S_k$ is red.

(2) The same inequality shows that $T_k$ forms a strict majority among the neighbors of each vertex of $D_k$. If every terminal has the opposite color to $S_k$, then $D_k$ agrees with $S_k$, so column $k$ says \yes.

(3) Suppose $D_k\cup S_k$ is red. Outside $T_k$, each vertex of $D_k$ sees the $4m_k$ red vertices of $S_k$ and only $3m_k+kb_k=4m_k-1$ other vertices. To have at least as many blue neighbors as red ones, it must therefore see strictly more blue than red vertices in $T_k$.
\end{proof}

\begin{lemma} \label{lem:switch}
Suppose $j<k$.
\begin{enumerate}
  \item Suppose column $k$ says \no. Then the cell $C_{j,k}$ is monochromatic. Furthermore, if $P_{j,k+1}$ is monochromatic, then $C_{j,k}$ and $P_{j,k+1}$ have the same color.
  \item If column $k$ says \yes\ and a strict majority of $T_j$ have the same color, then every output in $P_{j,k}$ has that color.
\end{enumerate}
\end{lemma}
\begin{proof}
First count the neighbors of an output in $P_{j,k}$ outside $U_{j,k}\cup U'_{j,k}$. In addition to its $8m_{k-1}+1$ readers, it has at most $8m_{k-1}$ neighbors to its left. In the first cell of the row these are the $8m_{k-1}$ vertices of $X_{k-1}$. In a later cell they are the vertices of $U_{j,k-1}\cup U'_{j,k-1}$, numbering $2b_{k-1}\leq 2(m_{k-1}-1)$.

(1) Suppose column $k$ says \no. By Lemma~\ref{lem:diagonal}, the equal-sized groups $D_k$ and $S_k$ have opposite colors and cancel at $U_{j,k}$. Likewise $D'_k$ and $S'_k$ cancel at $U'_{j,k}$. Every vertex of $U_{j,k}\cup U'_{j,k}$ now sees the same remaining set
\[
  C_{j,k}\cup P_{j,k+1},\qquad \text{of size } b_k+4m_k+1.
\]
Since $b_k$ is even, this size is odd. Thus $U_{j,k}\cup U'_{j,k}$ is monochromatic regardless of the colors in $P_{j,k+1}$.

Each output has at most $16m_{k-1}+1$ neighbors outside $U_{j,k}\cup U'_{j,k}$ by the count above. Each reader has only $8m_j+1\leq 8m_{k-1}+1$ such neighbors, since the sequence $(m_k)$ is increasing. As
\[
  |U_{j,k}\cup U'_{j,k}|=2b_k=4(4m_{k-1}+1)^2>16m_{k-1}+1,
\]
the whole cell takes the opposite color to $U_{j,k}\cup U'_{j,k}$. If $P_{j,k+1}$ is monochromatic, its $4m_k+1$ vertices outnumber the $b_k\leq m_k-1$ vertices of $C_{j,k}$ after cancellation. Thus $U_{j,k}\cup U'_{j,k}$ takes the opposite color to $P_{j,k+1}$, and $C_{j,k}$ copies $P_{j,k+1}$.

(2) Suppose column $k$ says \yes. We may assume $D_k\cup S_k$ is red. Then $D'_k\cup S'_k$ is blue by Lemma~\ref{lem:diagonal}. At each vertex of $U_{j,k}$ the $8m_k$ red vertices form a strict majority, and at each vertex of $U'_{j,k}$ the $6m_k$ blue vertices do so, since
\[
  8m_k>6m_k>b_k+4m_k+1.
\]
Thus $U_{j,k}$ is blue and $U'_{j,k}$ is red. Their contributions cancel at every reader and every output in $C_{j,k}$.

Each reader now sees $T_j$ and its own output. Since $|T_j|$ is even, a strict majority in $T_j$ has a margin of at least two. The single output cannot overturn it, so all readers take the opposite color to that majority. Each output has $8m_{k-1}+1$ such readers and at most $8m_{k-1}$ neighbors to its left. Hence every output takes the majority color of $T_j$.
\end{proof}

\begin{lemma}
For every $k$, column $k$ says \yes\ if and only if every column $\ell > k$ says \no.
\end{lemma}
\begin{proof}
($\Rightarrow$) Suppose column $k$ says \yes. By Lemma~\ref{lem:test}(3), a strict majority of $T_k$ have the opposite color to $S_k$. If any later column says \yes, let $\ell$ be the least such index. By Lemma~\ref{lem:switch}(2), $P_{k,\ell}$ takes the majority color of $T_k$. By minimality of $\ell$, every column between $k$ and $\ell$ says \no. Applying Lemma~\ref{lem:switch}(1) successively from right to left shows that $P_{k,k+1}$ has the same color as $P_{k,\ell}$. Thus $P_{k,k+1}$ and $S_k$ have opposite colors, contrary to Lemma~\ref{lem:test}(1).

($\Leftarrow$) Suppose every column $\ell>k$ says \no. By Lemma~\ref{lem:switch}(1), every cell $C_{k,\ell}$ is monochromatic. In particular, $P_{k,\ell+1}$ is monochromatic, so the same lemma shows that consecutive cells agree. All cells in row $k$ thus have the color of $P_{k,k+1}$, which is the color of $S_k$ by Lemma~\ref{lem:test}(1). Each terminal in $T_k$ meets every reader of this row and has only finitely many other neighbors, namely those in $D_k$. If a terminal in $T_k$ had the color of $S_k$, it would have infinite degree but only finitely many neighbors of the opposite color. Hence all terminals in $T_k$ have the opposite color to $S_k$. By Lemma~\ref{lem:test}(2), column $k$ says \yes.
\end{proof}

This final lemma yields the contradiction explained at the beginning of Section~\ref{sec:cons}. This proves Theorem~\ref{thm}.

\bibliographystyle{plain}
\bibliography{unfriendly_partitions}

\end{document}